\documentclass[11pt]{article}
\usepackage[inner=1.05in,outer=1.05in,top=.8in,bottom=.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathcal C}
\newcommand{\W}{W_1}
\newcommand{\I}{\mathsf I}
\title{The entropy cost of exact quantum marginals\\[3pt]\large A spectral transport law}
\author{John Tripodo}
\date{December 2026}
\makeatletter
\renewcommand{\@maketitle}{\newpage\null\vskip 0.3em
\begin{center}{\LARGE\bfseries \@title\par}\vskip .8em
{\large \@author\par}\vskip .35em {\small\@date}\end{center}\par\vskip .6em}
\makeatother

\hypersetup{pdftitle={The entropy cost of exact quantum marginals},pdfauthor={John Tripodo}}
\begin{document}
\maketitle
\begin{abstract}
How little entropy can a joint quantum state have when both marginals are fixed exactly? We show that its minimum is the Wasserstein distance between their spectral surprise distributions, up to an additive correction logarithmic in the marginal entropies and independent of dimension. The same minimum is the entropy cost of a fully recorded efficient instrument producing a specified exact average output. For tensor powers, writing $\Delta=S(B)-S(A)$ and $\sigma_X$ for the standard deviation of spectral surprisal, the cost is $n|\Delta|+O(\log n)$ when $\Delta\ne0$, and $\sqrt{2n/\pi}\,|\sigma_B-\sigma_A|+o(\sqrt n)$ when $\Delta=0$. The latter coefficient can vanish. All constructions retain rare eigenvalues. A nonconcentrating example shows why entropy difference alone is insufficient.
\end{abstract}

\section{The problem and the answer}
Let \(B\) and \(A\) be finite-dimensional density matrices, with no equality of dimensions assumed. Denote their von Neumann entropies by \(S(B)\) and \(S(A)\), using natural logarithms throughout. Consider the minimum
\[
\C(B,A)=\min\{S(\Omega):\Omega\geq0,\ \tr\Omega=1,\ 
\tr_A\Omega=B^T,\ \tr_R\Omega=A\}.
\]
Here the transpose is taken in a fixed basis on the reference system \(R\); the value is invariant under local basis changes. Its feasible set is compact and nonempty.

Write the positive eigenvalues of \(B\) as \((b_i)\) and of \(A\) as \((a_j)\). Draw an eigenvalue with its own probability and define
\[
\I_B=-\log b_i,\qquad \I_A=-\log a_j.
\]
Thus \(\E\I_B=S(B)\). Let \(J_X=\lfloor \I_X/\log2\rfloor\) for \(X=B,A\), and let
\[
 W=\W(\operatorname{law}(\I_B),\operatorname{law}(\I_A)).
\]
The Wasserstein distance uses the absolute difference on the real line and is the minimum over classical couplings of the two scalar distributions. No smoothing or removal of rare eigenvalues is allowed.

\begin{theorem}[Dimension-independent spectral transport]\label{thm:main}
For arbitrary finite-dimensional states \(B,A\),
\begin{align*}
\C(B,A)&\geq \max\big\{|S(B)-S(A)|,\ 
W-H(J_B)-H(J_A)-2\log2\big\},\\
\C(B,A)&\leq W+2H(J_B)+2H(J_A)+\log24 .
\end{align*}
Moreover \(H(J_X)\leq1+\log(1+S(X)/\log2)\). In particular,
\[
\C(B,A)=W+O\!\left(1+\log(1+S(B)+S(A))\right),
\]
with absolute constants independent of the two Hilbert-space dimensions.
\end{theorem}

The additive correction is dimension independent, but it is not necessarily small in absolute terms. For example, if each marginal entropy is 100 bits, the guaranteed upper correction from the entropy-only bound is $(4[1+\log101]+\log24)/\log2\approx37.0$ bits. The bounds can be vacuous for two qubits (see the exact known benchmark below), and the upper estimate alone does not give zero cost even when $W=0$. Proposition~\ref{prop:reduction} supplies that exact zero criterion. Whether a logarithmically growing correction is genuinely necessary in this general law remains open.

Carlen, Lebowitz and Lieb~\cite[Sec.~1.1]{cll} already posed this optimization; Javidian et al.~\cite[Sec.~V-B, Eq.~(23)]{jabj} also considered it, giving a feasible diagonal, hence classical, coupling heuristic. The transport formulation uses a classical statistic of each spectrum but optimizes over all quantum couplings. A classical joint probability distribution with these marginals has entropy at least \(\max\{S(A),S(B)\}\); quantum coherence can make the per-copy joint-state entropy rate as low as their entropy difference. In particular two identical, maximally mixed states can be coupled purely, regardless of their dimension. For distinct spectra, the relevant cost is transport between their entire surprisal distributions, not just their means.

Coudron and Harrow~\cite[Defs.~2, 8 and Sec.~4]{ch} introduced the same weighted log-Schmidt-probability distributions and bounded-degree bipartite flows in studying pure-state communication cost. Our quantity is different: exact mixed-state marginal entropy (or full efficient measurement-record entropy), measured by \(W_1\) with explicit logarithmic correction, rather than their \(W_\infty\) (and smoothed lower bound) and bipartite communication. Related fluctuation costs are already central to entanglement theory: Hayden and Winter~\cite{hw} and Harrow and Lo~\cite{hl} give communication lower bounds for pure-state transformations and dilution, and Harrow~\cite{spread} explains the role of entanglement spread in coherent protocols. Kumagai and Hayashi~\cite{kh} obtain second-order rates for fidelity-constrained distribution and pure-state LOCC conversion using Rayleigh--normal laws. These results concern communicated resources or approximate pure-state conversion, rather than the complete Shannon record of an exact average mixed-state output considered here. Recent marginal-constrained entanglement-cost problems~\cite{mrs,llrwz} likewise use different prescribed marginals and objectives, and quantum optimal transport~\cite{fecz} minimizes a linear cost observable on a quantum coupling rather than its joint entropy. Classical entropy coupling~\cite{yu,kov} minimizes the entropy of a joint \emph{probability} distribution. Compton et al.~\cite[Defs.~3.1--3.3; Thms.~3.4, 4.1]{compton} introduce a classical profile entropy whose two-marginal value is \((S(B)+S(A)+W)/2\), by monotone coupling of the surprisal quantiles. Their greedy classical coupling comes within \(1/e\) nats of that lower bound. This is an antecedent for the spectral statistic, not a bound on the coherent matching-label record. Theorems~\ref{thm:main} and~\ref{thm:iid} concern the probability of a matching label, retaining coherence within that label. This distinction is responsible for the different regularized values.

\section{Physical meaning: complete measurement records}
An efficient finite instrument is a list of rectangular Kraus operators \(K_x:\mathcal H_B\to\mathcal H_A\), one corrected Kraus operator per recorded outcome, satisfying
\[
\sum_x K_x^\dagger K_x=I_B,\qquad
\sum_x K_x B K_x^\dagger=A.
\]
Its cost is \(H(p)\) for \(p_x=\tr(K_x B K_x^\dagger)\). We allow pure workspace and corrected Kraus operations, but no hidden unrecorded Kraus mixing, side information or catalyst. The requirement is equality of the full average output operator, not equality on each branch. These resource restrictions matter.

\begin{proposition}[Standard coupling reduction]\label{prop:reduction}
The infimum of this complete record entropy over all such instruments equals \(\C(B,A)\) and is attained. It vanishes precisely when the positive spectra of \(B\) and \(A\) coincide.
\end{proposition}
\begin{proof}
Use an eigenbasis of \(B\) on the input and its conjugate basis on the reference, relative to the fixed transpose basis. Then \(\lvert\psi_B\rangle=\sum_i\sqrt{b_i}\lvert\bar i,i\rangle\) has reference marginal \(B^T\).
The subnormalized vectors \(\phi_x=(I_R\otimes K_x)\psi_B\) give a coupling \(\Omega=\sum_x\lvert\phi_x\rangle\langle\phi_x\rvert\) and \(S(\Omega)\le H(p)\) by the entropy bound for a pure ensemble. Conversely, diagonalize a feasible coupling and write its subnormalized orthogonal eigenvectors as \(\phi_x\). Its support lies in \(\supp B^T\otimes\mathcal H_A\): the trace against the complementary reference projector is zero, and positivity then implies that the complementary row and column blocks vanish. Reshape the vectors as \(K_x\sqrt B\), using the inverse square root on the positive support only. The two marginal equations give \(\sum K_x^\dagger K_x=P_B\) and \(\sum K_x B K_x^\dagger=A\). Complete the input kernel with one rank-one operator per missing input basis vector, into any output unit vector; these outcomes have probability zero. The nonzero record probabilities are the eigenvalues of \(\Omega\), so equality holds. The coupling minimum exists by compactness and entropy continuity. Zero entropy means a pure coupling, and the Schmidt decomposition gives the positive-spectrum criterion in both directions.
\end{proof}

This reduction is the familiar entropy-exchange representation~\cite{schu}, not an additional information law. Notice that the reference in the proof parametrizes possible instruments; it is not a promise to preserve correlations with an inaccessible reference. If branchwise outputs were required to equal \(p_x A\), this model and its cost could change substantially. Catalytic single-shot state conversion, such as that of Boes et al.~\cite{boes}, has still different allowed resources.

\section{Proof of the spectral transport law}
We give both bounds constructively. In particular, the upper bound is a finite exact construction, not an approximate typical-subspace argument.

\subsection{The matching construction}
A probability matrix \(w=(w_{ij})\) with row sums \(b_i\) and column sums \(a_j\) is a classical transport plan. Partition its positive entries into matchings of the bipartite support graph: each color has at most one edge at any input vertex and at any output vertex. Set
\[
 K_c=\sum_{(i,j)\,\in\,c}\sqrt{w_{ij}/b_i}\,\lvert j\rangle\langle i\rvert .
\]
Within a color, distinct rows and columns cancel cross-terms in both marginal equations. Summing the colors yields exactly the prescribed input completeness on its support and output \(A\); add zero-probability kernel outcomes as in Proposition~\ref{prop:reduction}. The record probability of \(c\) is its total transport weight.

A useful plan comes from arranging two normalized finite probability vectors as consecutive intervals partitioning \([0,1)\). Assign each pair the length of its intersection. The marginal identities are then exact. Index the two consecutive interval lists by integers \(i,j\). If a row has positive overlaps at columns \(j<j'\), the \(j'-j-1\) intervening intervals are contained in that row interval, with positive overlap length left over at both ends. Thus \(j'-j-1<L/\ell\) when the row length is at most \(L\) and each column interval length is at least \(\ell\); the same argument applies to columns. Write \(R_0\) for the maximum of the largest row length divided by the smallest column length and the largest column length divided by the smallest row length. The direct residue coloring
\[
 c(i,j)=(i+j)\bmod D,\qquad D=\lceil R_0+1\rceil
\]
is a matching coloring: distinct positively overlapping indices in one row or column differ by less than \(D\). Its entropy is at most \(\log D\), and \(D\le R_0+2\).

\subsection{Upper bound}
Let a spectral bin of \(B\) contain \(m\) positive eigenvalues and have mass \(P\). Its normalized probabilities lie in \([1/(2m),2/m]\), since the ratio of any two eigenvalues in one bin is at most two. The analogous output bin has size \(k\) and mass \(Q\). Couple the bin labels using the joint law induced by an optimal scalar surprisal coupling. Conditional on a bin pair, use the interval construction above. The length ratio \(R_0\) is no larger than \(4\max(m/k,k/m)\). Since \(\max(m/k,k/m)\ge1\), the residue color count is at most \(6\max(m/k,k/m)\). Include both bin labels and the color in the recorded outcome. The chain rule yields
\[
H(p)\le H(J_B)+H(J_A)+\E|\log m-\log k|+\log6.
\]
This classical plan need not itself reproduce the optimal joint law of the precise surprisals. That optimal law is needed only in the next scalar estimate: within a bin,
\[
|\log m-\I_B-\log P|\le\log2,
\qquad
|\log k-\I_A-\log Q|\le\log2 .
\]
Taking expectations under the optimal scalar coupling, whose induced bin-pair law is the one used in the instrument, gives
\[
\E|\log m-\log k|
\le W+H(J_B)+H(J_A)+2\log2.
\]
Combine these bounds and Proposition~\ref{prop:reduction}.

\subsection{Lower bound}
Araki--Lieb gives the first lower bound~\cite{al}. For the transport bound, take any feasible coupling \(\Omega\). By positivity and the two marginal constraints it is supported on the product of the two positive spectral supports. Pinch with the product of its two spectral bin projections on that support. Write \(\Omega'=\bigoplus_{jk}\Omega_{jk}\) and \(q_{jk}=\tr\Omega_{jk}\). Pinching leaves the two prescribed marginals unchanged. The isometry copying the joint projection label to an environment preserves total entropy and leaves that environment diagonal with probabilities \(q\). Araki--Lieb therefore gives
\[
S(\Omega')\le S(\Omega)+H(q)\le S(\Omega)+H(J_B)+H(J_A).
\]

For an unnormalized positive block \(T=\Omega_{jk}\) of trace \(q=q_{jk}>0\), use spectral entropy \(S(T)=-\tr(T\log T)\), including \(0\log0=0\). Since \(S(T)=qS(T/q)-q\log q\) and its two partial traces \(T_R,T_A\) have the same scaling, Araki--Lieb on \(T/q\) yields
\[
 S(T)\ge |S(T_R)-S(T_A)|-q\log q.
\]
The two partial traces are dominated by their respective original bin marginals. If \(j\ge k\), \(T_R\le 2^{-j}I\) implies \(S(T_R)\ge qj\log2\), and the output bin dimension is at most \(2^{k+1}\), so \(S(T_A)\le q(k+1)\log2-q\log q\) by the normalized entropy bound. Combining cancels the trace terms and gives \(S(T)\ge q(j-k-1)\log2\). Interchanging the sides handles \(k\ge j\); a block of zero trace is zero. Entropy is additive over the unnormalized direct-sum blocks, hence
\[
S(\Omega')\ge(\log2)\E_q|j-k|-\log2.
\]
Construct an actual coupling of the two surprisal laws by first drawing \((j,k)\sim q\) and then drawing each precise surprisal independently conditional on its bin. The two fractional offsets from the bin endpoints lie in \([0,\log2)\), so their difference has absolute value at most \(\log2\). Consequently
\[
W\le(\log2)\E_q|j-k|+\log2.
\]
Combining gives the second lower bound in Theorem~\ref{thm:main}, with the stated constant. No joint law of spectral eigenvectors of \(\Omega\) has been assumed.

Finally a nonnegative integer random variable of mean \(\mu\) has entropy at most that of the geometric law of mean \(\mu\), by nonnegative relative entropy:
\[
H(J)\le(1+\mu)\log(1+\mu)-\mu\log\mu\le1+\log(1+\mu).
\]
For \(\mu=0\) the variable is deterministic. Apply this with \(\E J_X\le S(X)/\log2\). This completes the proof of Theorem~\ref{thm:main}.

\section{Tensor powers: exact first and second order}
Let \(C_n=\C(B^{\otimes n},A^{\otimes n})\),
\(\Delta=S(B)-S(A)\), and \(V_X=\operatorname{Var}(\I_X)\).
The product eigenbasis partitions into types \(T_B,T_A\); each type class has uniform probability conditional on its type.

\begin{theorem}[Finite exact iid law]\label{thm:iid}
For every positive integer \(n\),
\[
n|\Delta|\le C_n\le n|\Delta|+\sqrt{n(V_B+V_A)}
+2H(T_B)+2H(T_A)+\log3.
\]
If \(\Delta\ne0\), the square-root term can be replaced by
\((V_B+V_A)/(2|\Delta|)\). Thus \(C_n/n\to|\Delta|\), with no approximation of the output.
If \(\Delta=0\), then
\[
\lim_{n\to\infty}\frac{C_n}{\sqrt n}
=\sqrt{\frac{2}{\pi}}\,|\sqrt{V_B}-\sqrt{V_A}|.
\]
\end{theorem}
\begin{proof}
Choose the two type labels independently, according to their exact masses, and couple uniform words within the pair by interval overlaps. Here \(R_0=\max(m/k,k/m)\), so the color count is at most \(3\max(m/k,k/m)\). Including both type labels, the record cost is at most
\[
 H(T_B)+H(T_A)+\E|\log m-\log k|+\log3.
\]
Here \(\log m=\I_{B^{\otimes n}}+\log P(T_B)\) exactly, and similarly for \(A\). The independent surprisal difference \(X\) has mean \(n\Delta\) and variance \(n(V_B+V_A)\). Thus \(\E|X|\le n|\Delta|+\sqrt{n(V_B+V_A)}\). When \(\Delta\ne0\), change sign if needed; the mean \(\mu=n|\Delta|>0\) then satisfies \((-X)_+\le(X-\mu)^2/(4\mu)\), and \(\E|X|\le\mu+\operatorname{Var}(X)/(2\mu)\). This proves the finite upper bounds. The lower bound is Araki--Lieb. A support of size \(d\) has at most \((n+1)^d\) types, making both type entropies logarithmic in \(n\).

For the second-order statement, Theorem~\ref{thm:main} differs from \(W\) by \(O(\log n)\). When the entropy means coincide, subtract their common mean and scale by \(1/\sqrt n\) in the Wasserstein problem. Write \(\sigma_X=\sqrt{V_X}\). For \(\sigma_X>0\), each standardized centered tensor surprisal converges weakly to a standard normal \(Z\) by the iid central limit theorem, and its second moment is exactly one.

Here is an elementary transport argument, avoiding any quantile regularity assumption. Clip both standardized laws to a grid of spacing \(\delta\) on \([-R,R]\), taking \(2R/\delta\) integral. The pointwise displacement is at most \(\delta+x^2/R\). For fixed grid, every bin's mass in either law converges to its standard normal mass (the boundaries have measure zero). Match the minimum of the two masses in each bin and transport the unmatched residual arbitrarily across grid representatives. If the residual mass is \(\eta_n\to0\), this exact coupling, lifted conditionally within bins, has expected distance at most \(2\delta+2/R+2R\eta_n\). Thus the Wasserstein distance of the two standardized laws tends to zero. Also their first absolute moments tend to \(\E|Z|=\sqrt{2/\pi}\): apply weak convergence to the bounded continuous truncation \(\min(|x|,R)\), and use \(0\le |x|-\min(|x|,R)\le x^2/R\) for the tails.

For any coupling of centered normalized variables \(X,Y\), \(\E|X-Y|\ge|\E|X|-\E|Y||\). This gives the required limiting lower bound. Conversely, for a coupling \(U,V\) of the standardized laws,
\[
\E|\sigma_B U-\sigma_A V|\le \sigma_B\E|U-V|+|\sigma_B-\sigma_A|\E|V|.
\]
Taking infima and the preceding limits gives the matching upper bound. If one variance vanishes, its centered law is a point mass and the transport cost is exactly the other absolute moment; if both vanish it is zero. In the equal-entropy case, two zero variances imply uniform positive spectra of the same rank, hence exactly zero record cost at every tensor power. This proves the stated second-order coefficient in all cases.

For comparison, when \(\Delta\ne0\), the same independent surprisal difference used above yields the sharper \emph{classical} bound \(n|\Delta|\le W\le n|\Delta|+(V_B+V_A)/(2|\Delta|)\). This constant correction is for \(W\), not a constant upper bound on the instrument record excess: the latter still includes the spectral-bin or type entropy terms.
\end{proof}

\begin{corollary}[Asymptotic record cost]
For fixed finite states and $\sigma_X=\sqrt{V_X}$,
\[
C_n=\begin{cases}
n|\Delta|+O(\log n), & \Delta\ne0,\\
\sqrt{2n/\pi}\,|\sigma_B-\sigma_A|+o(\sqrt n), & \Delta=0.
\end{cases}
\]
In the second case the leading coefficient can be zero when the surprisal standard deviations coincide. This does not imply exact zero cost at a finite block size, which still requires equal positive spectra of the two block states.
\end{corollary}
This is the direct reformulation of Theorem~\ref{thm:iid}.

\subsection{Why entropy alone is insufficient}
The exact first-order iid law does not extend to arbitrary correlated sequences merely because they have equal entropy rates. Let \(B_n\) be uniform on \(2^n\) orthogonal vectors. Let \(A_n\) put mass one half on one additional vector and spread the remaining half uniformly over \(2^{2n}\) orthogonal vectors, padding the spaces if necessary. Then
\[
S(B_n)=n\log2,\quad S(A_n)=(n+1)\log2,\quad W=n\log2.
\]
Indeed the first surprisal is deterministic and the second takes values \(\log2\) and \((2n+1)\log2\), each with probability one half. The bin entropies are \(H(J_B)=0\) and \(H(J_A)=\log2\) for \(n\ge1\), so Theorem~\ref{thm:main} yields \(C_n=n\log2+O(1)\). The entropy difference is only one bit, but the unavoidable coupling entropy is extensive. This separates a scalar entropy-rate law from the spectral transport law.

\section{Checks, scope, and earlier work}
\begin{itemize}
\item For one-shot two-qubit marginals with smaller eigenvalues \(a\le b\le1/2\), set \(\delta=b-a\). The state
\[
|\psi\rangle\langle\psi|+\delta|01\rangle\langle01|,
\qquad \psi=\sqrt{1-b}|00\rangle+\sqrt a|11\rangle,
\]
has the required marginals (in the appropriate order) and spectrum \((1-\delta,\delta,0,0)\). Klyachko's known maximal joint eigenvalue bound~\cite[Thm.~6.3.1, Eq.~(6.9)]{kly}, also implied in this case by Bravyi's two-qubit inequalities~\cite[Eq.~(2)]{bravyi}, makes this spectrum majorize all feasible spectra. Thus the minimum is binary entropy \(h(\delta)\). This is a known spectral benchmark, not a new theorem claimed here.
\item The mathematical quantity is neither heat nor work. A classical record may have a thermodynamic erasure cost under separately specified reservoir assumptions; no such physical assumption enters the above result.
\item We do not require the same output on every outcome, preservation of a correlated inaccessible reference, efficient implementation, or bounded Kraus rank. These are distinct problems.
\item Carlen--Lebowitz--Lieb and Javidian et al. already pose the optimization. Schumacher's entropy exchange and the pure-ensemble argument give the operational reduction. Winter~\cite[Props.~5, 14]{win} constructs exact couplings with controlled fidelity or leading eigenvalue for entropy continuity; these are different objectives. The proposed contribution is the two-sided dimension-independent \(W_1\) characterization and its exact tensor-power consequences.
\end{itemize}

\paragraph{Verification status.}
This work is primarily AI-generated mathematical research under human direction. The \href{https://github.com/jjtripodo-lgtm/exact-quantum-marginals-lean/tree/ddb13bdc6480b8895f041924153fc0180a512f6c}{companion Lean development and theorem map}, pinned at commit \texttt{ddb13bdc6480}, records independent strict-kernel checks of the actual arbitrary finite PSD operational infimum equality, attainment and zero-cost positive-spectrum criterion, the two-sided finite transport law with its stated constants over all Borel probability couplings, the entropy-only bin correction, the finite exact iid type-entropy bounds (including the refined nonzero-gap upper), and the first- and equal-entropy second-order tensor operational limits. The weak CLT, explicit finite-grid coupling, uniform second-moment truncation, centered Gaussian absolute moment and exact positive spectral law reindexing are checked, not assumed transport limits. These endpoints admit singular PSD states and zero variance. The illustrative non-iid calculation and known two-qubit regression are written arguments; the whole manuscript has not been mechanically transcribed or independently externally reviewed, and official protected Palomar verification has not yet been performed; no registry acceptance is claimed. Priority beyond the cited prior art remains unverified.

\paragraph{Licence.} This manuscript is licensed under the \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International licence}.

\end{document}